\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=1in,vmargin=0.89in]{geometry}

\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={Riemann\textquoteright s 1865 Geometric Construction for Abelian Integrals Fails for Even Spin},pdfauthor={C. M. Hong},pdfstartview=FitH}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\R}{\mathbb R}

\newcommand{\subhead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{29 December 2026.\quad DOI \href{https://doi.org/10.5281/zenodo.25736080}{10.5281/zenodo.25736080}}
\IfFileExists{Riemanns_1865_Geometric_Construction_for_Abelian_Integrals_Fails_for_Even_Spin.zip}{%
  \immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{Riemanns_1865_Geometric_Construction_for_Abelian_Integrals_Fails_for_Even_Spin.zip} >>} file {Riemanns_1865_Geometric_Construction_for_Abelian_Integrals_Fails_for_Even_Spin.zip}%
  \edef\efstream{\the\pdflastobj}%
  \immediate\pdfobj{<< /Type /Filespec /F (Riemanns_1865_Geometric_Construction_for_Abelian_Integrals_Fails_for_Even_Spin.zip) /UF (Riemanns_1865_Geometric_Construction_for_Abelian_Integrals_Fails_for_Even_Spin.zip) /Desc (Lean sources, scope, verification log and manuscript) /EF << /F \efstream\space 0 R >> >>}%
  \edef\effile{\the\pdflastobj}%
  \pdfnames{ /EmbeddedFiles << /Names [(Riemanns_1865_Geometric_Construction_for_Abelian_Integrals_Fails_for_Even_Spin.zip) \effile\space 0 R] >> }%
  \newcommand{\leanarchive}{The Lean archive is embedded in this PDF.}%
}{\newcommand{\leanarchive}{The Lean archive accompanies this paper as a separate ZIP file.}}
\title[Riemann's construction fails for even spin]{Riemann's 1865 Geometric Construction for\\ Abelian Integrals Fails for Even Spin}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Hh}{\mathcal H}
\newcommand{\C}{\mathbb C}
\newcommand{\ind}{\operatorname{ind}}

\newcommand{\spn}{\operatorname{spin}}
\newcommand{\area}{\operatorname{area}}
\begin{document}
\begin{abstract}
In 1865 Riemann described the surface of an Abelian integral with paired zeros as a parallelogram with smaller parallelograms removed. On a general curve of genus $g\ge3$, every holomorphic one-form with $g-1$ distinct double zeros admits this construction, with all holes strictly inside one fundamental parallelogram. Yet the construction fails for every such form of even spin, even with curved sides. On a very general curve, the ratios of removed area to final area for each such form are countable and dense in $(0,\infty)$. Curves on which density fails for some form are nevertheless Zariski dense. Allowing arbitrary starting surfaces, we determine the maximum number of cutouts outside a proper algebraic subset of each spin component. It is $g-1$ for odd spin and $g-3$ for even spin.
\end{abstract}
\maketitle

\section{When does the construction work?}
Can the surface of an Abelian integral be drawn as one parallelogram with smaller parallelograms cut out? Riemann described this picture to Friedrich Prym in 1865 for a differential whose zeros coalesce in pairs. We ask whether the zero orders alone suffice. We assume $g\ge3$ and the $g-1$ double zeros are distinct. We identify opposite sides by translations, and the closed holes are embedded and pairwise disjoint.

\subhead{Theorem A (general curves)}
\emph{On a general curve of genus $g\ge3$, every holomorphic one-form with $g-1$ distinct double zeros admits $g-1$ straight cutouts strictly inside one fundamental parallelogram of a flat torus.}

\subhead{Theorem B (even spin)}
\emph{No even-spin differential of this type admits the construction, even if the holes have curved sides or cross a fundamental boundary on the torus.}

We prove Theorem B in \S2. Theorem~\ref{main} gives the sharp count on each component of the stratum of differentials. Corollary~\ref{curves} deduces Theorem A on the space of curves. Here and below, a general curve is one outside a proper Zariski closed subset of $\mathcal M_g$. Curves supporting even examples lie on a divisor.

\subhead{Open question}
Does every odd-spin differential of this type admit $g-1$ straight cutouts inside a single fundamental parallelogram? After normalization to unit area, the set of exceptions, if nonempty, is a finite union of proper affine invariant submanifolds (\S3). The lattice examples in \S3 obstruct area density alone.

\subhead{The text}
In his reply of 27 March 1865, Riemann distinguishes one sheet from several \cite[p.~103]{R}. He writes $w=\int\varphi(s,z)\,dz/F_s(s,z)$ and explains the square condition on $\varphi$ by pairing the $2p-2$ zeros, where $p=g$. He describes the image as follows \href{https://www.e-rara.ch/download/pdf/5620195.pdf\#page=11}{(p.~104)}.
\begin{quote}\small
\emph{Die Fläche, welche die Werte von $w$ repräsentiert, wird dann ein Parallelogramm, dessen Seiten die Bilder des $p$\textsuperscript{ten} Paares $(a,b)$ sind, und aus welchem $p-1$ Parallelogramme ausgeschieden sind, in deren jedem die vier Eckpunkte Bilder Eines Punktes sind, in welchem $\frac{\varphi}{\partial F/\partial s}$ unendlich klein von der zweiten Ordnung wird.}
\end{quote}
\begin{quote}\small
\interlinepenalty=10000 The surface representing the values of $w$ then becomes a parallelogram whose sides are the images of the $p$th pair $(a,b)$ and from which $p-1$ parallelograms have been removed, in each of which the four vertices are images of a single point at which $\frac{\varphi}{\partial F/\partial s}$ becomes infinitesimal of the second order.
\end{quote}
Riemann returns parenthetically to $p=2$. His phrase \emph{bei beliebigem $p$} on \href{https://www.e-rara.ch/download/pdf/5620195.pdf\#page=12}{p.~105} concerns differential equations. It supplies context without asserting a universal quantifier. We test the embedded picture. Signed regions and overlapping sheets lie outside this question.

The early discussion of Abelian functions in the lecture notes associates them with odd characteristics \cite[p.~10]{R}. The later hyperelliptic calculation expressly allows even characteristics and counts one such effective characteristic in genus three \cite[pp.~35--39]{R}. An odd-only reading would therefore be a substantive restriction.

Klein, in the pages cited by the editors \cite[pp.~60--77]{K}, allows opposite sides to be translated arcs. On p.~73 he warns that straight sides cannot always be arranged. On pp.~75--76 he presents figures as examples, including a difference of two parallelograms in genus two, and allows other configurations. This warning bears directly on the interpretation. We therefore treat curved boundaries as well.

\section{The obstruction and a counterexample}
Here a translation surface is a compact connected Riemann surface $X$ with a nonzero holomorphic one-form $\omega$. Away from its zeros, integrating $\omega$ gives local plane coordinates with translations as transition maps. Write $\Hh_g=\Hh(2^{g-1})$ for the stratum with $g-1$ distinct double zeros, with the convention that $\Hh_1$ consists of flat tori. If $(\omega)=2D$, its spin is
\[
  \spn(X,\omega)=h^0(X,\mathcal O_X(D))\pmod 2 .
\]
For $g\ge3$, $\Hh_g$ has one component of each parity. In genus three the even component is the hyperelliptic component \cite[Theorems 1 and 2, Appendix A.4]{KZ}.

\subhead{Regular cutouts}
Take an embedded closed disk in the regular part of a translation surface. Its boundary consists of four piecewise smooth sides in cyclic order $a,b,a^{-1},b^{-1}$, with opposite sides paired by translations in the flat coordinates. We require a regular collar, ordinary corners of angles in $(0,2\pi)$ and smooth regular side interiors. A straight cutout is an embedded Euclidean parallelogram. Remove the open disk and glue opposite sides. The four corners become one point of angle $6\pi$, since the interior angles sum to $2\pi$ by cancellation of the turns along opposite sides. Thus the genus increases by one and a double zero is added. For several cutouts we require pairwise disjoint closed disks on the same starting surface.

\begin{lemma}\label{par}
A regular cutout preserves spin when all original zero orders are even.
\end{lemma}
\begin{proof}
For straight sides this is Chen and Faraco's Lemma~3.8 \cite{CF}. We give the argument for curved sides. For a smooth simple closed curve $c$ avoiding the zeros let $\ind(c)$ count turns of its tangent in the flat framing. The spin quadratic form satisfies $q([c])=1+\ind(c)\pmod2$. Its Arf invariant is the sum of $q(a_i)q(b_i)$ over symplectic pairs \cite[\S3.1, (4)]{KZ}.

Keep the old basis away from a slightly enlarged disk. Its annular collar on the exterior, after the inner boundary is paired, is a once-punctured torus. Indeed it retracts onto the two glued edges with one common vertex. Take corresponding interior points of two opposite sides. Join them through the exterior collar by a simple arc following one boundary interval, crossing the seams normally at its ends. In the quotient this gives a smooth loop. Doing this for the other pair gives a basis of the new handle. Under the retraction each loop runs once around the intervening edge, with the two partial segments on the other edge cancelling in homology.

To compute either index, join the endpoints back by a simple arc inside the disk, with matching tangent directions so the two arcs form a smooth Jordan curve. Its index is $\pm1$ in the regular enlarged disk. The interior arc alone closes smoothly on the flat torus obtained by pairing the sides of the \emph{filled} disk. This torus is regular since the four interior angles sum to $2\pi$. The closed arc crosses the corresponding seam once and is essential. Its index is zero, since an essential simple loop on a flat torus is isotopic through embeddings to a straight loop. The tangent turns add, so the exterior loop has odd index. Both new $q$-values are zero. The old indices are unchanged.
\end{proof}

\begin{theorem}[Theorem B]\label{disproof}
The construction from a torus misses the entire even component of $\Hh_g$ for every $g\ge3$. In genus three a counterexample is the smooth completion of
\begin{equation}\label{curve}
 y^2=x^8-1,\qquad \omega=x^2\,dx/y.
\end{equation}
\end{theorem}
\begin{proof}
A flat torus has trivial half-canonical bundle and hence odd spin. Apply Lemma~\ref{par} to each cutout.

The double cover in \eqref{curve} has eight simple branch points, so its genus is three. At the branch points $\omega=dy/(4x^5)$ is regular and nonzero. At infinity put $u=1/x$ and $w=y/x^4$. Then $w^2=1-u^8$ and $\omega=-du/w$, again regular and nonzero. Hence $(\omega)=2P+2Q$ with $P,Q=(0,\pm i)$. Even the numerator in Riemann's expression is a square, since $F_y=2y$ and $\varphi=2x^2$.

A function with at most simple poles at $P,Q$ is regular on the affine $(u,w)$-curve, hence is $A(u)+wB(u)$ with polynomial $A,B$. The involution preserves the allowed poles, so the two summands separately have at most simple poles there. Since $u,w$ have pole orders $1,4$ at both points, $B=0$ and $\deg A\le1$. Thus $1,u$ form a basis of the sections of $\mathcal O_X(P+Q)$. The spin is even.
\end{proof}

\section{The sharp number of cutouts}
A presentation of $S\in\Hh_g$ with $k$ cutouts starts from $B\in\Hh_{g-k}$ and performs the indicated operations in disjoint regular disks. We allow $k=0$. Write $m(S)$ for the maximum with straight sides, $m_c(S)$ for the maximum allowing curved sides. The area statistic of a presentation is
\begin{equation}\label{ratio}
 A=\frac{\sum_i\area(D_i)}{\area(B)-\sum_i\area(D_i)} .
\end{equation}
The denominator is the area of $S$. In particular the statistic need not be less than one.

\begin{theorem}\label{main}
For $g\ge3$ define $h$ to be $1$ on the odd component of $\Hh_g$ and $3$ on the even component. Then
\[
                   m(S)\le m_c(S)\le g-h.
\]
Outside a proper Zariski closed subset of each component, both maxima equal $g-h$. In odd spin the $g-1$ closed parallelograms can all lie strictly inside one fundamental parallelogram of the starting torus.

If $g>h$, then outside a countable union of proper Zariski closed subsets the ratios \eqref{ratio} for straight presentations with $g-h$ cutouts form a countable dense subset of $(0,\infty)$. In odd spin we may impose the same strict containment. On the unit-area slice these conclusions hold on a dense $G_\delta$ of full Masur--Veech measure.
\end{theorem}
\begin{proof}
The starting surface has the same spin by Lemma~\ref{par}. Its genus is positive, and genus two with one double zero has odd spin. Indeed $h^0(\mathcal O(P))=1$, since a second section would give a map of degree one to the sphere. This proves both upper bounds. If $g=h$, the empty presentation suffices. Assume $k=g-h>0$.

\subhead{Two starting surfaces}
Use the unit square torus for $h=1$. For $h=3$ identify the vertical sides of the unit square and pair the six equal top intervals with the bottom intervals in reverse order by translations. This is the familiar one-cylinder reversal \cite[\S2.5]{Z}. At the seams, consecutive top intervals identify bottom endpoints two steps apart modulo six. There are two classes, each containing three top and three bottom half-disks, hence two double zeros.

\par\medskip
\noindent\begin{minipage}[c]{.34\linewidth}
\centering
\setlength{\unitlength}{1pt}\begin{picture}(112,100)
\linethickness{.45pt}
\put(2,13){\framebox(108,74){}}

\put(2,11){\line(0,1){4}}
\put(2,85){\line(0,1){4}}
\put(11,94){\makebox(0,0){\scriptsize $1$}}
\put(11,5){\makebox(0,0){\scriptsize $6$}}
{\color{inkblue}\put(11,87){\makebox(0,0){\rule{2pt}{2pt}}}\put(101,13){\makebox(0,0){\rule{2pt}{2pt}}}\qbezier(11,87)(56,50)(101,13)}
\put(20,11){\line(0,1){4}}
\put(20,85){\line(0,1){4}}
\put(29,94){\makebox(0,0){\scriptsize $2$}}
\put(29,5){\makebox(0,0){\scriptsize $5$}}
{\color{inkblue}\put(29,87){\makebox(0,0){\rule{2pt}{2pt}}}\put(83,13){\makebox(0,0){\rule{2pt}{2pt}}}\qbezier(29,87)(56,50)(83,13)}
\put(38,11){\line(0,1){4}}
\put(38,85){\line(0,1){4}}
\put(47,94){\makebox(0,0){\scriptsize $3$}}
\put(47,5){\makebox(0,0){\scriptsize $4$}}
{\color{inkblue}\put(47,87){\makebox(0,0){\rule{2pt}{2pt}}}\put(65,13){\makebox(0,0){\rule{2pt}{2pt}}}\qbezier(47,87)(56,50)(65,13)}
\put(56,11){\line(0,1){4}}
\put(56,85){\line(0,1){4}}
\put(65,94){\makebox(0,0){\scriptsize $4$}}
\put(65,5){\makebox(0,0){\scriptsize $3$}}
{\color{inkblue}\put(65,87){\makebox(0,0){\rule{2pt}{2pt}}}\put(47,13){\makebox(0,0){\rule{2pt}{2pt}}}\qbezier(65,87)(56,50)(47,13)}
\put(74,11){\line(0,1){4}}
\put(74,85){\line(0,1){4}}
\put(83,94){\makebox(0,0){\scriptsize $5$}}
\put(83,5){\makebox(0,0){\scriptsize $2$}}
{\color{inkblue}\put(83,87){\makebox(0,0){\rule{2pt}{2pt}}}\put(29,13){\makebox(0,0){\rule{2pt}{2pt}}}\qbezier(83,87)(56,50)(29,13)}
\put(92,11){\line(0,1){4}}
\put(92,85){\line(0,1){4}}
\put(101,94){\makebox(0,0){\scriptsize $6$}}
\put(101,5){\makebox(0,0){\scriptsize $1$}}
{\color{inkblue}\put(101,87){\makebox(0,0){\rule{2pt}{2pt}}}\put(11,13){\makebox(0,0){\rule{2pt}{2pt}}}\qbezier(101,87)(56,50)(11,13)}
\put(110,11){\line(0,1){4}}
\put(110,85){\line(0,1){4}}
\end{picture}
\end{minipage}\hfill
\begin{minipage}[c]{.62\linewidth}
\small\textsc{Figure 1.} The even starting surface, drawn with the vertical direction compressed. Identify the two vertical sides. On the top and bottom, glue intervals with matching labels by translation. The blue segments become six closed geodesics. Each meets every other one once at the centre. Pairwise intersection numbers are unchanged if the common crossing is separated by a small perturbation.
\end{minipage}\par\medskip

Here is a direct spin check. Join the corresponding midpoints of each interval pair by a straight crossing of the square. The resulting loops $e_1,\ldots,e_6$ have index zero. Every pair of distinct crossings meets transversely once, since the endpoint order is reversed. Concurrent intersections cause no difficulty for pairwise intersection numbers. In mod-two homology put $s_j=e_1+\cdots+e_j$, $s_0=0$. The three pairs
\[
 (s_{2i}+e_{2i+1},\ s_{2i}+e_{2i+2}),\qquad i=0,1,2,
\]
have symplectic intersection matrix, so form a basis. The $q$-value of a sum of $n$ distinct crossings is $n+\binom n2$ modulo two. The products for the three pairs are $1,0,1$, giving even spin.

As a direct check, $q$ vanishes on $1+\binom63+\binom64=36$ vectors. On a torus with two cutouts its expression in the adapted basis is $a+b+ab+cd+ef$ over $\mathbb F_2$, which vanishes on only $28$ vectors. Thus no relabelling of the $64$ classes can identify these two forms.

\subhead{Prescribing an area}
Both starting surfaces contain the open unit square. For $0<t<1$ divide it into $k$ vertical strips of width $1/k$ and take the concentric rectangle of width $t/k$ and height $t$ in each. Their closures are disjoint, lie in the open square and have total area $t^2$. Thus $A=t^2/(1-t^2)$ takes every positive value. The resulting surface lies in the required component by Lemma~\ref{par} and the component classification.

\subhead{Why this gives an open set}
First work without area normalization and with a local marking. Mark one corner of each rectangle on $B$. The set $E$ of old zeros and marked points has $h-1+k$ elements. Take relative periods of $(B,E)$ and vary the two complex side vectors of each rectangle independently. Strict containment, positive orientation and disjointness persist under small changes. For example, triangulate a slightly enlarged polygonal neighborhood of each rectangle in the flat coordinate, extend to a triangulation with auxiliary regular marks and then forget the auxiliary marks using local sections. Positivity of the finitely many triangle areas persists. The sides may be redrawn in the resulting regular neighborhoods.

It matters that the corners are marked but the \emph{shapes} are free. If we varied only the common size of our $k$ rectangles, a measure-zero family could result. We take the two vectors at each corner as free complex parameters. Nearby parallelograms need neither be rectangular nor have equal areas.

The period map here has full rank for a topological reason. Take a symplectic basis on $B$ outside the disks and supplement it by the two seam loops on each new handle. This gives an absolute integral basis, as is seen by splitting off the disjoint punctured tori. Complete it to a relative basis by a tree of paths joining the old zeros and the chosen corners. Choose the paths initially in the complement of the disk interiors, ending in exterior sectors, and transport them locally. After gluing their endpoints give exactly the zeros of $S$. Their periods and the old absolute periods are unchanged, while the two seam periods are the side vectors, up to signs and order. Changing the lifts can add integral combinations of seam periods. Thus the change of parameters is invertible and triangular. The complex dimension check is
\[
     \underbrace{2h+(h-1+k)-1}_{\text{marked base}}+2k=3g-2.
\]
For $h=1$ there are no old zeros. The tree has $k-1$ paths joining the $k$ marked corners, and the last mark fixes translation. By the relative period coordinate theorem \cite{W} the image contains a neighborhood. Forgetting markings locally amounts to an open quotient. Scaling to unit area is open by the product decomposition into positive scale and area-one shape. The statistic \eqref{ratio} varies continuously on this chart and is unchanged by scaling.

For the torus, keep the last mark at fixed real coordinates relative to the origin and the two varying period vectors of the outer parallelogram. This specifies the origin continuously. Choose the nearby lifts of all other marks continuously as well. At the initial configuration each closed rectangle has positive distance from the boundary. Strict containment therefore persists throughout a smaller open chart.

There is also a direct polygon chart for the even starting surface. Replace the six bottom intervals by vectors $e_1,\dots,e_6$ close to $(1/6,0)$, use them in reverse order along the top from left to right, and vary the side vector $v$ near $(0,1)$. The chains remain transverse to $v$ and separated. Their endpoints match under the same identifications. The seven edge classes form a relative basis since the polygon has one face, all vertices are zeros and its cellular boundary cancels in pairs. The $k$ corner positions add $k$ periods from a fixed zero. This gives $7+k+2k=3g-2$ independent vectors after gluing. In these coordinates, strict inward half-plane inequalities at the four vertices of a hole and strict separation in strips transverse to $v$ suffice. They hold at the square model and persist locally.

\subhead{One interval on the stratum}
Fix a nonempty open interval $J\subseteq(0,\infty)$. In the unit-area component let $U_J$ be the interior of the set admitting a straight $k$-cutout presentation with $A\in J$. In odd spin require strict containment in one outer parallelogram. The preceding construction makes $U_J$ nonempty. Every element of $\mathrm{SL}_2(\R)$ moves the base, holes and outer boundary together, preserving areas and containment. The action is by homeomorphisms, so $U_J$ is invariant. Thus a surface with dense orbit belongs to every $U_J$.

The complement of $U_J$ is closed and invariant, in particular under the upper triangular subgroup. The component itself is closed in the unit-area stratum. By Eskin, Mirzakhani and Mohammadi \cite[Theorem~2.2]{EMM} this complement is a finite union of proper affine invariant submanifolds. Their positive cones are algebraic in the stratum by Filip \cite[Theorem~1.1]{Fi}. Write $Z_J$ for the union of these cones. It is proper since $U_J$ is nonempty. The ratio is unchanged by scaling, so every surface outside $Z_J$ admits the required presentation for $J$.

Take $J=(0,\infty)$. One straight presentation with $k=g-h$ cutouts attains both upper bounds. This proves the assertion about the maxima. Taking instead all intervals with positive rational endpoints proves density outside the countable union of the corresponding $Z_J$. On the unit-area slice each $U_J$ is conull by full support and ergodicity of the Teichmüller flow \cite{FM,M,V}. Their countable intersection is therefore a dense $G_\delta$ of full measure.

\subhead{The exact exceptional set in odd spin}
Start at \emph{any} strict presentation in one fundamental parallelogram. Lift the holes into that parallelogram. Fix one marked corner in coordinates relative to the outer periods to account for translation. The remaining $k-1$ positions, the $2k$ sides and the two periods vary freely near the given data. The positive distances between holes and from the boundary persist. The same seam and tree basis recovers the parameters locally. Thus the locus of such presentations with $A\in J$ is itself open, since $A$ varies continuously. For $J=(0,\infty)$ the unit-area complement of $U_J$ is therefore exactly the failure locus in the open question. Each member of its finite decomposition may contain smaller orbit closures.

\subhead{Countability}
Each pair of sides of a straight cutout gives two loops on $S$ based at the new zero. Their translation vectors are absolute periods $u_i,v_i$, ordered so that $\det(u_i,v_i)>0$. On a unit-area surface the removed area is
\[
   A=\sum_{i=1}^{k}\det(u_i,v_i),\qquad
   u_i,v_i\in\left\{\int_\gamma\omega:\gamma\in H_1(S;\mathbb Z)\right\}.
\]
The finitely generated period group is countable, so the set of values is countable.
\end{proof}

\subhead{Why density can fail}
If all absolute periods lie in a lattice of covolume $c$, every such determinant is an integral multiple of $c$. No positive value below $c$ is possible. For example, take either square model above with rational $t$ and at least one cutout, then normalize. All its periods lie in a scaled rational grid, so even a surface attaining the sharp number of cutouts can fail the density conclusion.

\section{General curves and very general curves}
For a general curve we exclude one proper Zariski closed subset of $\mathcal M_g$. For a very general curve we allow a countable union of such subsets. Both conclusions hold almost everywhere in the smooth Lebesgue measure class.

\begin{corollary}[Theorem A]\label{curves}
Fix nonempty open intervals $J_1,\ldots,J_n\subseteq(0,\infty)$ with $n\ge1$. On a general curve $X$ of genus $g\ge3$ there are exactly $2^{g-1}(2^g-1)$ projective holomorphic forms with $g-1$ distinct double zeros. For every such form and every interval on the list there is a straight presentation with $g-1$ closed holes strictly inside one fundamental parallelogram and ratio \eqref{ratio} in that interval.

On a very general curve the ratios for each form are countable and dense in $(0,\infty)$. No single proper Zariski closed subset suffices for this density assertion.
\end{corollary}
\begin{proof}
\subhead{Passing to curves}
Fix an interval $J$ on the list. On the odd component the exceptional set $Z_J$ from \S3 is invariant under nonzero complex scalars by rotation and dilation. Its projectivization $B_J$ is proper and Zariski closed. Indeed, in a local algebraic trivialization of the tautological line, membership can be tested on a nonvanishing section. One may work on a finite level cover throughout.
 
The algebraic forgetful map
\[
 F:P=\mathbb P\Hh_g^{\mathrm{odd}}\longrightarrow\mathcal M_g
 \qquad\text{has}\qquad \dim_{\C}P=2g+(g-1)-2=3g-3.
\]
The connected smooth orbifold $P$ is irreducible. Thus $\dim B_J<3g-3$, so the Zariski closure of $F(B_J)$ is proper in $\mathcal M_g$. This uses the dimension bound for algebraic images and requires no estimate on fibre size. Off this closure, \emph{every} odd form of the required type on the curve has a presentation for $J$. Since $\mathcal M_g$ is irreducible, a finite list costs only one proper closed subset. Taking the single interval $(0,\infty)$ gives existence.

\subhead{Counting the forms}
Let $L^2\simeq K_X$ and $0\ne s\in H^0(X,L)$. A square $s^2$ with $n<g-1$ distinct zeros lies in a projective stratum of dimension $2g+n-2<3g-3$. The finitely many resulting images have proper algebraic closures. If $s$ has simple zeros and $h^0(L)\ge2$, choose an independent section $r$. Then $[(s+tr)^2]$ stays in the same stratum for small $t$ and has nonzero derivative $2sr\bmod\C s^2$ in the fibre. Here the forgetful map is taken on the \emph{full} projectivized stratum $\mathbb P\Hh_g$, including both spin components. The dimensions agree, so the point is critical. Explicitly, take two points away from the zeros of $s$ at which $r/s$ differs. In local frames write the values of $(s,r)$ as $(a,b)$ and $(c,d)$. The ratio of the two evaluations $((a+tb)/(c+td))^2$ has derivative $2a(bc-ad)/c^3\ne0$ at zero.

Work on a smooth finite level cover to remove automorphisms. The critical locus is algebraic by the rank condition. Its image is constructible by Chevalley's theorem and null by Sard's theorem. A dense constructible subset contains a nonempty Zariski open set and hence has positive measure. The critical values therefore have proper algebraic closure, also after finite descent. This argument uses constructibility essentially.

Consequently on a general curve every effective theta characteristic has a single section up to scalar and its zeros are simple. It is odd, and every odd characteristic is effective. The inverse to squaring is $[\omega]\mapsto\mathcal O_X(\tfrac12\operatorname{div}\omega)$. This proves Theorem A. The classical count of odd characteristics gives the formula \cite{F,FV,KZ}. See also Gendron \cite[Theorem~5.7 and Proposition~5.16]{G}. Taking intervals with positive rational endpoints and using countability from \S3 proves the very general assertion.

\subhead{Sharpness}
The count just proved shows that $F$ is dominant. In a marked period chart before normalization, forms with all relative periods in $\mathbb Q+i\mathbb Q$ are dense \cite{W}. Clearing the finitely many denominators puts all absolute periods in one lattice. Normalization merely scales it. By \S3 each of these forms fails area density. Their projective classes are analytically dense in $P$, so their images meet every nonempty Zariski open subset of $\mathcal M_g$. Indeed its inverse image is nonempty by dominance and analytically open by continuity. This proves sharpness.
\end{proof}

\subhead{Where the even examples lie}
Curves carrying an effective even theta characteristic form the theta-null divisor \cite{F}. In genus three this is exactly the hyperelliptic locus. A degree-two bundle with two independent sections gives a double cover of the line, since a base point would leave a degree-one pencil. Conversely the hyperelliptic pencil has two sections and its square is canonical in genus three. Thus \eqref{curve} lies on this divisor, while almost every genus-three curve has $28$ projective forms in the corollary. 

\section{Relation to earlier work}
Bowman and Kwapisz \cite[Theorem~2 and Fig.~7]{BK} prove the genus-two stamped-torus result, allowing degeneracy. They warn that a given stamp need not fit inside a fundamental parallelogram. For even spin, Theorem~\ref{disproof} excludes a presentation on the torus itself. The surgery occurs in the work of Chenakkod, Faraco and Gupta \cite{CFG}, and Chen and Faraco \cite[\S3.3]{CF} prove preservation of parity, including for zero-volume handles. Our area result concerns positive-area embedded disks. The existing spin lemma already implies the straight-sided obstruction once the historical question is posed. Le Fils \cite{LF} realizes prescribed periods by gluing surfaces along slits. Faraco \cite[\S6.7.3]{Fa} describes the attachment of handles to a common base parallelogram. Here the surface is fixed and the question is how many disks can be removed from a starting surface to produce it.

\subhead{Scope of the Lean verification}
\leanarchive\ Lean~4 checks the affine embeddings, edge identifications and open families of polygon parameters. At each new corner it constructs a continuous map on a quotient neighborhood with one central preimage and three nearby preimages on the glued surface. It checks the cyclic gluing of twelve sectors, seam loops, linear transport, rational grids and spin arithmetic.

Theorem~\ref{main} and Corollary~\ref{curves} remain conditional in Lean. The theorem \texttt{Prym.theorem\_three} derives the measure assertion from hypotheses on geometry, indices, period charts and dynamics. In \texttt{Prym.Analytic}, the theorem \texttt{corollary\_four\_charts} derives both exceptional null sets from differentiable chart and pencil data using the Jacobian theorem. It requires the charts and theta-characteristic correspondence. The theorem \texttt{finite\_and\_countable} also uses orbit classification, algebraicity, constructibility and dimension hypotheses. The Zariski bound for the maxima is proved here on paper.
\par
\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work, Lean formalization and drafting text. The author directed the research.\par}


\clearpage
\begin{thebibliography}{CFG}
\bibitem{BK} A. Bowman and J. Kwapisz, \href{https://doi.org/10.1216/RMJ-2013-43-1-37}{Young person's guide to translation surfaces of genus two: McMullen's connected sum theorem}, Rocky Mountain J. Math. \textbf{43} (2013), 37--53.
\bibitem{CF} D. Chen and G. Faraco, \href{https://doi.org/10.1017/fms.2024.71}{Period realization of meromorphic differentials with prescribed invariants}, Forum Math. Sigma \textbf{12} (2024), e90, 1--114.
\bibitem{CFG} S. Chenakkod, G. Faraco and S. Gupta, \href{https://doi.org/10.1112/plms.12432}{Translation surfaces and periods of meromorphic differentials}, Proc. London Math. Soc. (3) \textbf{124} (2022), 478--557.
\bibitem{EMM} A. Eskin, M. Mirzakhani and A. Mohammadi, \href{https://doi.org/10.4007/annals.2015.182.2.7}{Isolation, equidistribution, and orbit closures for the $\mathrm{SL}(2,\R)$ action on moduli space}, Ann. of Math. (2) \textbf{182} (2015), no.~2, 673--721.
\bibitem{Fa} G. Faraco, \href{https://arxiv.org/abs/2607.14822}{The dark side of translation surfaces: It is not all about dynamics}, arXiv:2607.14822 (2026), \S6.7.3.
\bibitem{F} G. Farkas, \href{https://doi.org/10.1007/s00032-012-0178-7}{Theta characteristics and their moduli}, Milan J. Math. \textbf{80} (2012), no.~1, 1--24.
\bibitem{FV} G. Farkas and A. Verra, \href{https://doi.org/10.4007/annals.2014.180.3.3}{The geometry of the moduli space of odd spin curves}, Ann. of Math. (2) \textbf{180} (2014), no.~3, 927--970.
\bibitem{Fi} S. Filip, \href{https://doi.org/10.4007/annals.2016.183.2.5}{Splitting mixed Hodge structures over affine invariant manifolds}, Ann. of Math. (2) \textbf{183} (2016), no.~2, 681--713.
\bibitem{FM} G. Forni and C. Matheus, \href{https://doi.org/10.3934/jmd.2014.8.271}{Introduction to Teichmüller theory and its applications to dynamics of interval exchange transformations, flows on surfaces and billiards}, J. Mod. Dyn. \textbf{8} (2014), nos.~3--4, 271--436.
\bibitem{G} Q. Gendron, \href{https://doi.org/10.5802/aif.3187}{The Deligne--Mumford and the incidence variety compactifications of the strata of $\Omega\mathcal M_g$}, Ann. Inst. Fourier (Grenoble) \textbf{68} (2018), 1169--1240.
\bibitem{K} F. Klein, \href{https://archive.org/details/rieflachvolesung00klierich/page/n83/mode/2up}{\emph{Riemann'sche Flächen}}, I, zweiter Abdruck, Göttingen, 1894, pp.~60--77.
\bibitem{KZ} M. Kontsevich and A. Zorich, \href{https://doi.org/10.1007/s00222-003-0303-x}{Connected components of the moduli spaces of Abelian differentials with prescribed singularities}, Invent. Math. \textbf{153} (2003), 631--678.
\bibitem{LF} T. Le Fils, \href{https://doi.org/10.1093/imrn/rnaa263}{Periods of Abelian differentials with prescribed singularities}, Int. Math. Res. Not. IMRN (2022), no.~8, 5601--5616.
\bibitem{M} H. Masur, \href{https://doi.org/10.2307/1971341}{Interval exchange transformations and measured foliations}, Ann. of Math. (2) \textbf{115} (1982), 169--200.
\bibitem{R} B. Riemann, \href{https://www.e-rara.ch/download/pdf/5620195.pdf\#page=10}{Über die Abbildung der Verzweigungsfläche durch ein Integral erster Gattung}, Pisa, 27 March 1865, in M. Noether and W. Wirtinger (eds.), \emph{Bernhard Riemann's gesammelte mathematische Werke. Nachträge}, Teubner, Leipzig, 1902, IV.F, pp.~103--105. See also I, pp.~10--11, 35--39.
\bibitem{V} W. A. Veech, \href{https://doi.org/10.2307/1971391}{Gauss measures for transformations on the space of interval exchange maps}, Ann. of Math. (2) \textbf{115} (1982), 201--242.
\bibitem{W} A. Wright, \href{https://doi.org/10.4171/EMSS/9}{Translation surfaces and their orbit closures: an introduction for a broad audience}, EMS Surv. Math. Sci. \textbf{2} (2015), 63--108.
\bibitem{Z} A. Zorich, \href{https://doi.org/10.3934/jmd.2008.2.139}{Explicit Jenkins--Strebel representatives of all strata of Abelian and quadratic differentials}, J. Mod. Dyn. \textbf{2} (2008), 139--185.
\end{thebibliography}
\end{document}